\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[hidelinks,breaklinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\C}{\mathbf C}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Spec}{\operatorname{Spec}}
\title{A holomorphic form of degree at least two forces a
continuum-dimensional formal \texorpdfstring{$K_0$}{K0} cokernel}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\date{}
\hypersetup{pdftitle={A holomorphic form of degree at least two forces a continuum-dimensional formal K0 cokernel},
pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\begin{document}
\maketitle
\begin{abstract}
Let $X$ be smooth, connected and projective over $\C$ and suppose
$H^0(X,\Omega_X^q)\ne0$ for some $q\ge2$. The rational cokernel comparing
$K_0$ of its constant family over $\C[[t]]$ with the inverse limit over
the thickenings $t^n=0$ has dimension $2^{\aleph_0}$. It contains the
rationalization of $\prod_{n\ge1}\Z/\bigoplus_{n\ge1}\Z$, represented by
integral systems each of whose finite truncations lifts integrally.
Bloch, Esnault and Kerz proved nonsurjectivity for positive even-dimensional
varieties over $\Q$ with a nonzero top form. Pairing the diagonal Chern
character with a form of arbitrary degree detects differences of two
sections that agree modulo $t^n$. Independent coefficient differentials
force these differences to have unbounded growth incompatible with a
single algebraic class. The result applies in particular to smooth quintic
threefolds. On smooth projective curves the integral comparison is surjective.
The pairing is Severi's trace of a moving zero-cycle against a form,
evaluated through the diagonal as in Bloch and Srinivas; on curves
Grothendieck's existence theorem gives the surjectivity.
\end{abstract}

\section{The comparison}
A single holomorphic differential of degree at least two on $X$ forces
continuum many rationally independent failures of algebraization for the
Grothendieck group of its constant formal family. Write
\[
 R=\C[[t]],\qquad R_n=\C[t]/(t^n),\qquad X_A=X\times_{\C}\Spec A .
\]
We take $K_0$ of perfect complexes. The projective schemes here have
an ample line bundle, so their vector bundles compute this group
\cite[Cor.~3.9 and Prop.~3.10, p.~316]{TT}.
The map in question and its integral cokernel are
\[
   \iota_X:K_0(X_R)\longrightarrow \varprojlim_n K_0(X_{R_n}),
   \qquad Q_X=\operatorname{coker}(\iota_X).
\]
Rationalization of this target always takes place \emph{after} the
inverse limit. Grothendieck's existence theorem algebraizes a compatible
system of coherent sheaves on this proper family
\cite[III$_1$, Cor.~5.1.3 and Th.~5.1.4, pp.~149--150]{EGA}. Compatible classes can admit presentations $[E_n]-[F_n]$ at every level
even when the bundles $E_n$ and $F_n$ cannot be chosen compatibly.

\begin{theorem}\label{main}
If $X$ is a smooth connected projective complex variety with a nonzero
holomorphic $q$-form for some $q\ge2$, there is an injective homomorphism
\[
       \frac{\prod_{n\ge1}\Z}{\bigoplus_{n\ge1}\Z}
       \lhook\joinrel\longrightarrow Q_X
\]
which stays injective after tensoring with $\Q$. Every class in the image
has an integral representative in the inverse limit whose restriction at
each level belongs to the image of $K_0(X_R)$. Moreover,
$\dim_{\Q}(Q_X\otimes\Q)=2^{\aleph_0}$.
\end{theorem}

Bloch, Esnault and Kerz bound the coefficient differentials of a lift
by projecting its absolute Hodge Chern character
\cite[Lemmas~B.1--B.2 and Remark~B.4]{BEK}. Their Proposition~B.5 proves nonsurjectivity for a variety over
$\Q$ of positive even dimension with a nonzero top form. Remark~B.11
also treats smooth projective varieties over $\overline{\Q}$ mapping
surjectively to their examples \cite[Appendix~B, pp.~305--308]{BEK}.
Their Lemma~B.7 seeks classes in a global reduction kernel with
prescribed leading coefficient and integral lifts at each finite stage. We use their obstruction with
the trace of a moving zero-cycle against a $q$-form. This trace is
Severi's method of summing differentials over the points of a cycle
\cite[p.~540]{Severi}. Mumford credits Severi on pp.~196--197 and
proves the surface trace-vanishing theorem in \S2
\cite[p.~200]{Mumford}. For higher forms, Bloch and Srinivas use the
diagonal to deduce vanishing from a support condition on zero-cycles
\cite[\S1, Prop.~1]{BlochSrinivas}; see Voisin's proof
\cite[Th.~2.1.10, pp.~42--44]{Voisin}. Here the diagonal evaluates
a particular moving section. The moving and stationary
points in our construction have the same section at every order below
the first prescribed coefficient. This gives equality of the global
integral classes at those orders. A coordinate slice allows $q$ to be
smaller than $\dim X$, and independent sets of coefficients separate
infinitely many such systems.

For example a smooth quintic threefold in $\mathbf P^4_{\C}$ has
$K_X=\OO_X$ by adjunction and $H^0(X,\Omega_X^2)=0$ by weak Lefschetz
and Hodge decomposition \cite[\S1.1, Th.~1.1.4, p.~4]{Popa}.
Indeed the hyperplane class spans $H^2(X,\C)$ and has type $(1,1)$.
Its top $3$-form meets Theorem~\ref{main}.
It cannot dominate a positive even-dimensional smooth projective variety
with a top form: that variety would be a surface and its two-form would
pull back nontrivially in characteristic zero.

\section{The trace of a graph}
Let $d=\dim X$. Choose a countable algebraically closed subfield
$k\subset\C$ and a smooth connected projective $Y/k$ with
$Y_{\C}\simeq X$ and $\sigma\in H^0(Y,\Omega^q_{Y/k})$ nonzero.
Serre's projective comparison theorem identifies holomorphic and
algebraic forms \cite[\S12, Th.~1, p.~19]{GAGA}. Finitely many equations, transition functions and local
coefficients descend the pair to a finitely generated field over $\Q$.
Take its algebraic closure inside $\C$. Working relative to $k$ keeps
the differentials of transcendental complex coefficients.
For a $k$-algebra $A$, write $Y_A=Y\times_k\Spec A$.

\begin{lemma}\label{trace}
There are pullback-compatible homomorphisms
$\Theta_A:K_0(Y_A)\to\Omega^q_{A/k}$ for $A=R,R_n$.
For a section given by $s:\Spec A\to Y$, they satisfy
\[
               \Theta_A([\OO_{\Gamma_s}])=s^*\sigma
\]
with a fixed choice of product-order sign.
\end{lemma}

The diagonal allows the whole trace calculation to take place on a smooth
variety. Only functorial pullback is needed on the nonreduced thickenings.
\begin{proof}
Apply the degree-$d$ Hodge Chern character to a perfect complex, project
using the decomposition of differentials on the product, and take the
Serre trace on $Y$ after wedging with $\sigma$:
\[
\begin{aligned}
 K_0(Y_A)&\xrightarrow{\ch_d} H^d(Y_A,\Omega^d_{Y_A/k})\\
 &\longrightarrow H^d(Y,\Omega^{d-q}_{Y/k})\otimes_k\Omega^q_{A/k}
 \xrightarrow{\,\Tr_Y(-\wedge\sigma)\otimes1\,}\Omega^q_{A/k}.
\end{aligned}
\]
The middle projection follows from the product formula for K\"ahler
differentials and affineness of $\Spec A$. Explicitly $\ch_d$ is the trace of the $d$th Atiyah power followed by exterior
product and division by $d!$ \cite[proof of Th.~2.12, arXiv p.~43]{PTVV}.
Illusie's construction passes from the cotangent complex to ordinary
differentials and gives multiplicative total Chern classes on exact
triangles, compatible with derived pullback
\cite[V, Cor.~5.5.2 and (5.8.1)--(5.9.3), pp.~334--338]{Illusie}.
The resulting rational Chern character is additive. For the algebras used here one can descend a finite vector-bundle
presentation and its transition data to finitely generated subalgebras
of $A$ and pull back the character. The trace pairing on a proper smooth
variety is Serre duality \cite[Tag~0G8I, Lemma~50.24.3]{Stacks}.

On $Y\times Y$ the codimension-$d$ Chern character of $\OO_\Delta$ is
the Hodge cycle class of the diagonal. Indeed Grothendieck--Riemann--Roch
for the diagonal immersion gives its fundamental class in the first nonzero degree \cite[\S7, p.~113]{BS}.
One may compare Chow and Hodge classes after extending $k$ to $\C$;
faithful flatness descends the equality in coherent cohomology. Integration over the first factor of
$\mathrm{pr}_1^*\sigma\cup[\Delta]$ gives $\sigma$, since both projections
restrict to the identity on the diagonal. The only component which can
contribute is in
$H^d(Y,\Omega_Y^{d-q})\otimes_k H^0(Y,\Omega_Y^q)$.
After pullback by $1\times s$ the components of positive cohomological
degree on the second factor vanish. The diagonal is flat over that
factor and is a regular immersion, so its derived pullback is the
perfect sheaf $\OO_{\Gamma_s}$. This proves the formula, fixing the sign
once for all $A$.
\end{proof}

\section{Independent coefficient differentials}
Let $W=\Omega^1_{\C/k}$. Write $D_n$ for the map from
$\Omega^q_{R_n/k}$ to $(\bigwedge^q_{\C}W)[t]/(t^n)$ obtained by sending
$dt$ to zero and differentiating coefficients. The coefficientwise
derivation gives compatible maps from $\Omega^q_{R/k}$ for all $n$.
For $\tau\in\bigwedge^q W$, call the smallest subspace $E\subseteq W$
with $\tau\in\bigwedge^q E$ its support. This is the span of all
contractions with $q-1$ linear forms on $W$, as is seen by expanding
$\tau$ in a basis of a finite-dimensional space containing its factors.

\begin{lemma}\label{linear}
For any $\theta\in\Omega^q_{R/k}$ there is an $M$ such that the
coefficient of $t^n$ in $D_{n+1}(\theta|_{R_{n+1}})$ has support of
dimension at most $Mq(n+1)$ for every $n\ge0$. This bound also holds
after applying the exterior power of any linear projection on $W$.
\end{lemma}
\begin{proof}
Write $\theta=\sum_{\nu=1}^M h_{\nu0}\,dh_{\nu1}\wedge\cdots\wedge
dh_{\nu q}$. At order $n$ only the first $n+1$ coefficients of each
of the $Mq$ differentiated series occur. Their differentials span
the required space. A projection cannot increase its dimension. Expanding also the
undifferentiated coefficient gives at most $M\binom{n+q}{q}$ terms,
each a scalar times a wedge of exact coefficient differentials. A sum
of $a$ nonzero disjoint coordinate $q$-wedges needs at least $a$ such
terms for $q\ge2$, since its support has dimension $aq$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Bloch, Esnault and Kerz prescribe sums of independent two-wedges
using pairs of formal points \cite[Lemma~B.7]{BEK}. At order $n$ we
move $n^2$ points in
independent differential directions. All earlier coefficients of their
graph differences vanish integrally. We specify their fields of
definition to keep the higher coefficients of earlier points from
canceling the new ones.

At a $k$-point where $\sigma$ is nonzero choose \'etale coordinates
$x_1,\ldots,x_d$, centered at that point, so that on the smooth slice
$x_{q+1}=\cdots=x_d=0$ the form is
$f\,dx_1\wedge\cdots\wedge dx_q$ with $f$ a unit after shrinking.
The subslice $x_1=0$ maps \'etale and dominantly to an open in
$\mathbf A^{q-1}_k$ via $(x_2,\ldots,x_q)$.
For each $n\ge1$ choose $n^2$ tuples $(a_2,\ldots,a_q,b)$ such that
all entries of all tuples together are algebraically independent
over $k$. The generic tuple $(a_2,\ldots,a_q)$ lifts to a point $P$
of the subslice over a finite separable extension of $k(a_2,\ldots,a_q)$
in $\C$. The pointed \'etale lifting property
\cite[Tags~02HM, 00UP and 04GG]{Stacks} over the complete henselian ring $k(P,b)[[t]]$ gives two sections of the slice with
coordinates
\[
       s_0=(0,a_2,\ldots,a_q),\qquad
       s_n=(t^n b,a_2,\ldots,a_q).
\]
Use their base changes to $R$. Uniqueness of the lift with the specified
closed point makes $s_0=s_n$ over $R_n$. In particular the difference
of their structure sheaves is zero in $K_0(X_{R_n})$ itself. By
Lemma~\ref{trace}, after setting $dt=0$ its coefficient of order $n$ is
\[
        f(P)\,db\wedge da_2\wedge\cdots\wedge da_q .
\]
The factor $f(P)$ is nonzero, and the stationary section has zero
pullback since $dx_1=0$.

Let $\gamma_n\in K_0(X_R)$ be the sum of these $n^2$ graph differences.
For an integral sequence $c=(c_n)_{n\ge1}$ set
\[
 x_N(c)=\left.\sum_{1\le n<N}c_n\gamma_n\right|_{X_{R_N}} .
\]
Reduction of $\gamma_N$ on $R_N$ is zero, so these classes form a
compatible system. The displayed partial sum is an integral lift at
each level. A finitely supported sequence lifts simultaneously by the
same finite sum.

Extend all chosen transcendental entries to a transcendence basis of
$\C/k$. Their differentials belong to the corresponding basis of $W$.
At order $n$ project $W$ onto the subspace spanned by the $qn^2$ basis
elements chosen at that order. The coefficients of every earlier
section lie in its own $k(P,b)$. This field is separable algebraic over
the field of its tuple, so its coefficient differentials are killed by
the projection. The effect on the coefficient of order $n$ is
\[
\begin{array}{c|c|c}
\text{graph differences} & \text{reason} &\text{projected support dimension}\\
\hline
\gamma_j,\ j<n & \text{coefficients in the earlier fields}&0\\
c_n\gamma_n,\ c_n\ne0 & n^2\text{ disjoint nonzero }q\text{-wedges}& qn^2\\
\gamma_j,\ j>n & \text{sections agree modulo }t^{n+1}&0 .
\end{array}
\]
For the middle row, contract with $q-1$ dual coordinates in any one
tuple. As $q-1\ge1$, this kills the other tuples and recovers each
individual direction in the selected one.

If $x(c)$ lay in the rationalized image, clearing denominators and any
torsion in the \emph{integral} inverse limit would give
$m x(c)=\iota_X(z)$ for some $0\ne m\in\Z$ and $z\in K_0(X_R)$.
For every $c_n\ne0$ its projected coefficient has support of dimension
$qn^2$; Lemma~\ref{linear} for $\Theta_R(z)$ bounds it by $Mq(n+1)$.
This forces $c$ to have finite support. It establishes both the integral
injection and its rational counterpart.

For the dimension, index a countable set by the finite binary words.
The infinite sets of prefixes of two distinct infinite strings have
finite intersection. Their characteristic functions are linearly
independent modulo finite support and give $2^{\aleph_0}$ independent
rational vectors. Conversely each $K_0(X_{R_N})$ has at most continuum
cardinality, by finite affine presentations and gluing of bundles.
A countable product of such sets, its rationalization and its quotients
still have at most continuum cardinality.
\end{proof}

\section{Curves}
\begin{proposition}\label{curves}
For a smooth connected projective curve $X/\C$, the integral map
$\iota_X$ is surjective.
\end{proposition}
\begin{proof}
Weibel recalls the vanishing of the rank-and-determinant kernel on
curves in \cite[\S8, before (8.1)]{Weibel}. Each $X_{R_n}$ has
underlying dimension one. In degree zero the
Zariski descent spectral sequence for perfect $K$-theory
\cite[Th.~10.3, (10.3.2), p.~383]{TT} has only
$H^0(\underline{\Z})$ and $H^1(\OO^\times)$, since locally the rank and
the determinant identify $\mathcal K_0$ and $\mathcal K_1$ with these
coefficient sheaves. Rank splits the resulting extension and determinant
identifies its other term: on overlaps it sends the transition units to
the same units. Thus $K_0(X_{R_n})=\Z\oplus\Pic(X_{R_n})$ compatibly
with reduction. Given a compatible system, choose representatives of
its line bundles and isomorphisms between successive restrictions.
Grothendieck existence algebraizes the resulting formal line bundle.
Its inverse algebraizes too, and full faithfulness identifies their
tensor product with $\OO_{X_R}$. Its class, adjusted by a trivial
bundle of the prescribed virtual rank, is an integral lift.
\end{proof}

\section{Markers at a prescribed closed point}
Bloch, Esnault and Kerz ask in Lemma~B.7 for the leading form in a
prescribed local-cohomology direction \cite[p.~307]{BEK}. Fix a
$k$-point $z$ with \'etale coordinates $u_1,\ldots,u_d$ centered at
$z$, and choose their order. Write $\rho_z\in H^d(Y,\OO_Y)$ for the
image of the local residue class $1/(u_1\cdots u_d)$. Its pairing with
a top form is its value at $z$ in the chosen coordinates. This is
nonzero for some $z$ when a top form is nonzero
\cite[Lemma~B.6, p.~307]{BEK}. The construction below also prescribes
the common closed point of all the contributing sections.

Gorchinskiy and Tyurin prove vanishing of the Milnor symbol of two
principal units of orders $i,j$ modulo $t^n$ when $i+j\ge n$ and
$n$ is invertible, under the weak five-fold stability and invertible-$2$
hypotheses of their \S4 \cite[Cor.~4.2, p.~901]{GT}.
Bloch constructed the relative $K_2$ logarithm for split nilpotent
extensions of local rational algebras \cite[Th.~0.1 and \S1]{BlochLog}.
For an arbitrary rational algebra the Quillen-group vanishing follows
from the generalization of Maazen and Stienstra
\cite[Example~3.12, p.~287]{MS}, in the form given by Stienstra
\cite[(2.2.1) and (2.3.5), pp.~152--153]{Stienstra}.

\begin{lemma}\label{symbol}
For every commutative $\Q$-algebra $A$, $B=A[t]/(t^n)$, $n\ge2$,
$a,b\in A$ and positive $i,j$ with $i+j\ge n$, one has
$\{1-at^i,1-bt^j\}=0$ in $K_2(B)$.
\end{lemma}
\begin{proof}
Put $u=1-at^i$, $v=1-bt^j$, and $x=(1-u)/v$. In Stienstra's
convention the Dennis--Stein class $\langle x,v\rangle$ represents
$\{u,v\}$ and its relative logarithm is
$\sum_{s\ge1}x^s v^{s-1}dv/s$ modulo exact forms. Every summand is
zero because $t^i\,dv=0$, using $t^n=t^{n-1}dt=0$.
This proves the assertion.

The following cyclic-homology calculation gives the same vanishing in
the form used for the supported classes. Both units reduce to $1$,
and the split augmentation identifies the relative group with the kernel. The nilpotent relative group of a
$\Q$-algebra is uniquely divisible \cite[Consequence~1.4 and proof,
p.~392]{WeibelMV}. Goodwillie's comparison therefore identifies it
integrally with the additive group $HC_1(B,(t))$
\cite[Main Theorem, p.~348]{Goodwillie}. In degree one this is the
positive graded part of $\Omega^1_{B/\Q}/dB$.
For clarity one can test its trace in $\Omega^2_{B/\Q}$.
The map from relative cyclic degree one to Hochschild degree two
is the Connes boundary, which on ordinary forms is exterior
differentiation \cite[Props.~2.1.14, 2.3.3--2.3.4]{Loday}.
The product of unit classes has trace the exterior product of their
logarithmic derivatives \cite[Ex.~2.1, p.~597]{GW};
Goodwillie's comparison respects the Dennis trace
\cite[pp.~350--352]{Goodwillie}. This product is zero: every horizontal
term contains $t^n$ and every mixed term contains $t^{n-1}dt=0$.
On a positive graded piece of $\Omega^\bullet_{B/\Q}$, contraction
by the Euler derivation $t\partial_t$ divided by the degree is a
contracting homotopy \cite[Lemma~3.3, arXiv pp.~13--15]{GT}.
The closed relative cyclic one-form is thus
exact. Unique divisibility gives the integral assertion.
\end{proof}

\begin{proposition}\label{cube}
Suppose $d\ge2$ and let $a_1,\ldots,a_d\in\C$. For each $n\ge2$
there is an integral sum $\gamma$ of sections through $z$ whose
restriction to $Y_{R_n}$ vanishes with support at $z$. In the
projection of $\ch_d$ to
$H^d(Y,\OO_Y)\otimes_k\Omega^d_{\C/k}[[t]]$, with $dt$ sent to
zero, its coefficients below $m=n+d-2$ vanish. Its coefficient in
degree $m$ is $\rho_z\otimes da_1\wedge\cdots\wedge da_d$, up to the
fixed order sign.
\end{proposition}
\begin{proof}
Put $A_1=a_1t^{n-1}$, $A_i=a_it$ for $i>1$.
For each subset $I$ of $\{1,\ldots,d\}$ take the lifted section whose
$i$th coordinate is $A_i$ for $i\in I$ and zero otherwise. Form their
sum with signs $(-1)^{d-|I|}$. On an affine coordinate neighbourhood
where the residual fibre of the coordinate map over the origin is $z$,
invert all $u_i$ and take the product of units
$\alpha_i=(u_i-A_i)/u_i$ over $R_n$. Its first two factors have
zero product in $K_2$ by Lemma~\ref{symbol}, with coefficients
$a_i/u_i$ in the coordinate algebra with the $u_i$ inverted.

Take the localization boundaries successively along $u_i=0$, keeping
support in the intersection of the preceding divisors. By compatibility
with supported products, the result up to sign is the tensor product of
the differences of the two Koszul classes for $u_i-A_i$ and $u_i$,
respectively \cite[(3.15.4), Prop.~3.19 and Th.~7.4]{TT}. Each of the
$2^d$ terms is the corresponding section class: the coordinates form
a translated regular sequence by \'etale flatness, and its quotient
is \'etale over the Artinian local base with its single simple residual
point. Excision for support at $z$ identifies this calculation with
the global supported class. Since the originating unit product was
zero, the alternating sum vanishes with support.

Finally pair the projected class with any regular top form
$\omega=f\,du_1\wedge\cdots\wedge du_d$ near $z$. The smooth diagonal
calculation in Lemma~\ref{trace} evaluates this pairing on each section.
All sections missing a coordinate give zero. On the full section,
the coefficientwise pullback is
$t^m f(A_1,\ldots,A_d)\,da_1\wedge\cdots\wedge da_d$.
At degree $m$ the scalar is $f(z)$, which is exactly the pairing
with $\rho_z$. Serre duality for $H^d(\OO_Y)$ gives the assertion.
\end{proof}

The need to keep track of support is visible on
$Y=E_1\times E_2$ for two elliptic curves. On dual numbers take the
points with coordinates $(at,bt)$ and $(0,bt)$ in elliptic parameters
at the origins, with $a\ne0$. After proper pushforward to $E_{1,R_2}$
the determinant of their difference is $\OO(x-0)$ for the section
$x$ with parameter $at$. The Abel map $E_1\simeq\Pic^0(E_1)$ is an
isomorphism also on dual-number points \cite[Th.~2.1, p.~9]{Saito}, so this line bundle is
nontrivial. Thus this pair need not cancel in the global group.
Proposition~\ref{cube} gives a four-point cancellation on the surface.
For a point itself the comparison is the identity on $\Z$.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, gave an integral construction for
even-dimensional varieties with a top form, including the application of the relative
unit-symbol calculation to supported classes and the elliptic two-point example, in the unpublished manuscript
\emph{Grothendieck's local Lefschetz conjectures for algebraic cycles},
30 November 2026. Claude Opus 5.5 (Anthropic) at effort max examined
that argument and its antecedent in Bloch, Esnault and Kerz on
1 December 2026. GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort
max and GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra
developed the moving-graph argument, the arbitrary-degree assertion and
the size of the cokernel. Gemini~4 Neon (Google) at extra high effort
proofread the paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\raggedright

\endgroup
\end{document}